\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage{graphicx,booktabs,enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The sharp threshold for rough self-contraction},pdfauthor={}}
\newcommand{\R}{\mathbb R}
\newcommand{\diam}{\operatorname{diam}}

\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\setlist[enumerate]{itemsep=3pt,topsep=5pt}
\title{The sharp threshold for rough self-contraction\\[3pt]
\large Euclidean curves, Riemannian manifolds, and small rough angles}
\author{}
\date{Research draft \enspace$\cdot$\enspace 16 November 2026}
\begin{document}
\maketitle
\par\medskip{\small\noindent\textbf{Offered by Jonathan A. Noel, University of Victoria.} I am giving this draft away under \href{https://creativecommons.org/publicdomain/zero/1.0/}{\underline{CC0}}. If you check, develop and write up the proof, you are welcome to publish the resulting paper under your own names. A personal acknowledgement to me is optional. Please visit \href{https://proofsandpeople.org/\#P000027}{\underline{Proofs and People project P000027}} to join the team or volunteer to coordinate it.\par}\medskip

\vspace{-1.6em}
\begin{abstract}
For $d\ge2$, this draft proposes a proof that the sharp parameter below which every bounded roughly self-contracting curve in $\R^d$ has finite length is $1/(d-1)$. The finite-length argument works for arbitrary ordered curve fragments, including discontinuous maps. When $d\ge3$, a bounded continuous injective graph of infinite length is constructed at the critical parameter itself. The same sharp threshold and endpoint failure are established on complete smooth Riemannian manifolds. A separate compact Hilbert-space arc answers negatively the question whether a bounded self-contracted curve of infinite length forces an infinite subset with uniformly small rough angles. The proofs include their elementary geometric ingredients and comparisons with the earlier literature.
\end{abstract}
\noindent\small\emph{Status and provenance.} The proposed proofs, exposition and figure programs were generated with ChatGPT/Codex assistance. They are presented for collaborative mathematical verification, understanding and further development through \href{https://proofsandpeople.org/}{Proofs and People}. Correctness and novelty have not been independently established by human review.\normalsize

\section{The questions and the proposed answers}
\subsection{A three-point condition}
Let $I$ be an ordered subset of $\R$ and let $\gamma\colon I\to(X,d_X)$. We use the purely metric definition of Durand-Cartagena and Tyson \cite[Definition 4.1]{DT}. For $-1\le\lambda\le1$, the map is \emph{roughly $\lambda$-self-contracting} if
\begin{equation}\label{eq:rough}
 d_X(\gamma(t_2),\gamma(t_3))
 \le d_X(\gamma(t_1),\gamma(t_3))
      +\lambda d_X(\gamma(t_1),\gamma(t_2))
 \qquad(t_1\le t_2\le t_3).
\end{equation}
The definition imposes no continuity requirement. Reversing the order gives \emph{rough self-expansion}. Either orientation is called rough self-monotonicity. The length is
\[
 \ell(\gamma)=
 \sup_{\substack{t_0<\cdots<t_N\\t_i\in I}}
 \sum_{i=0}^{N-1}d_X(\gamma(t_i),\gamma(t_{i+1})).
\]
All finite-length assertions below bound this supremum. In particular, they also apply to any interval convention for locally rectifiable curves.

When $\lambda=0$, distance to a fixed future point can only decrease as the curve approaches it. Gradient trajectories of smooth convex functions supply familiar examples. If $\gamma'=-\nabla f(\gamma)$ and $t<s$, convexity and decrease of $f$ give
\[
 \frac{d}{dt}\frac12|\gamma(t)-\gamma(s)|^2
 =-\ip{\nabla f(\gamma(t))}{\gamma(t)-\gamma(s)}
 \le f(\gamma(s))-f(\gamma(t))\le0.
\]
This motivation and extensions to quasiconvex functions are developed by Daniilidis, Ley and Sabourau \cite{DLS}. The parameter $\lambda$ permits a controlled increase in distance, measured against the chord traversed during that increase.

\subsection{The Euclidean threshold}
Following Question 5.1 of \cite{DT}, define
\begin{equation}\label{eq:threshold}
 \lambda_0^*(X)=\sup\left\{\lambda_0\in(-1,1]\ \middle|\ 
 \begin{gathered}
 \text{every bounded rough $\lambda$-self-monotone curve}\\[-2pt]
 \text{has finite length for $\lambda<\lambda_0$}
 \end{gathered}\right\}.
\end{equation}
For the spaces treated here, our finite-sample estimates imply the same answer with the original paper's convention.

\begin{theorem}[Euclidean threshold]\label{thm:euclid}
For every $d\ge2$,
\[
 \boxed{\lambda_0^*(\R^d)=\frac1{d-1}.}
\]
More precisely, put $c_d=1/(d-1)$.
\begin{enumerate}
\item For $\lambda<c_d$ there is $C(d,\lambda)<\infty$ such that every bounded rough $\lambda$-self-monotone map satisfies
$\ell(\gamma)\le C(d,\lambda)\diam\gamma(I)$.
This holds for arbitrary ordered parameter sets.
\item For $d\ge3$ there is a bounded continuous injective graph over a compact interval in $\R^d$ of infinite length satisfying \eqref{eq:rough} at $\lambda=c_d$ in both orientations.
\end{enumerate}
\end{theorem}

Thus the first failure below $1$ occurs in dimension three. The critical values in dimensions $2,3,4,5$ are $1,1/2,1/3,1/4$, respectively. In dimension one the threshold is also $1$. At $\lambda=1$, every curve satisfies \eqref{eq:rough} by the triangle inequality. For example, the planar graph of $t\sin(1/t)$, completed at $t=0$, is bounded and has infinite length. Its variation diverges by sampling $t_j=1/(\pi/2+j\pi)$, whose function values alternate in sign with magnitudes comparable to $1/j$.

\begin{theorem}[Riemannian threshold]\label{thm:riemann}
Let $M$ be a connected complete smooth Riemannian manifold of dimension $d\ge2$, equipped with its Riemannian distance. Then $\lambda_0^*(M)=1/(d-1)$. For $d\ge3$, the endpoint infinite-length graph can be placed in any coordinate neighbourhood.
\end{theorem}

The Euclidean arguments occupy Sections~\ref{sec:positive} and~\ref{sec:construction}. Finite versions of the construction lead to a quantitative estimate in Section~\ref{sec:finite}. Section~\ref{sec:manifold} gives the local distance comparison and the manifold proof. Section~\ref{sec:sra} treats Question 5.8 of \cite{DT}.

\section{Sources and the geometry of the argument}\label{sec:context}
The finite-length theory begins with length estimates of Manselli and Pucci for steepest descent curves of quasiconvex functions \cite{MP}. Daniilidis, Ley and Sabourau introduced the self-contracted formulation and proved the continuous planar result \cite{DLS}. Daniilidis, David, Durand-Cartagena and Lemenant established rectifiability in every finite Euclidean dimension, including discontinuous curves \cite{DDDL}. Their introduction explains the relation to the mean-width method of Manselli and Pucci. Longinetti, Manselli and Venturi independently developed the theory for steepest descent curves of quasiconvex families \cite{LMV}. Stepanov and Teplitskaya later proved finite length for bounded self-contracted curves in arbitrary finite-dimensional normed spaces \cite{ST}.

The parameterized metric relaxation comes from Daniilidis, Deville and Durand-Cartagena \cite{DDD}. They use the name $\lambda$-curve and orient time in the expanding direction. Their Proposition 2.4 supplies the angular estimate that starts our proof. Their Theorem 3.5 gives finite length for continuous curves when $\lambda<1/d$, and their Theorem 5.3 proves the planar cone-condition result throughout $\lambda<1$. They also construct bounded infinite-length three-dimensional curves for the weaker cone condition at parameters at least $1/\sqrt5$. That condition tests tangent directions against past points. Equation~\eqref{eq:rough} tests all ordered triples. The distinction is explicit in their Proposition 2.6 and Example 2.7.

Durand-Cartagena and Tyson extend rectifiability to sufficiently small positive parameters in spaces free of sufficiently large small-rough-angle configurations \cite{DT}. Their proof builds on Zolotov's work \cite{Z}. They ask for the sharp threshold and observe that they know no such free space whose threshold is strictly below one. Euclidean spaces are free of these configurations, by the large-angle phenomenon of Erd\H{o}s and F\"uredi \cite{EF}, as explained in \cite[Proposition 2.7]{DT}. The endpoint construction below would therefore also settle that possibility negatively.

Several classical ingredients deserve separate identification. Carath\'eodory's theorem reduces a convex-hull witness in $\R^m$ to $m+1$ points. We recall its elementary proof when needed. The regular-simplex scalar product $-1/m$ is also familiar from spherical packing, including Rankin's simplex configurations \cite{Rankin}. Our application uses this constant for a convex-hull obstruction among tangent projections. The one-dimensional gap count has the same component-counting mechanism as Kruskal's minimum-spanning-tree construction \cite{Kruskal}. We spell out the identity connecting them in Remark~\ref{rem:mst}.

Discretizing directions is another recurring ingredient. Daniilidis, Ley and Sabourau split planar directions into horizontal and vertical classes in \cite[Sections 3--5]{DLS}. Finite spherical nets enter the higher-dimensional estimates in \cite[Section 3]{DDDL} and \cite[proof of Theorem 3.5]{DDD}. Our finite net discretizes the normals supplied by Lemma~\ref{lem:slab}, after which a projection and a component count control the length.

The additional steps presented in this draft are the tangent-projection maximization, its use with finitely many projection directions, and the ordered gap count that controls the original steps. The counterexample is specified by weighted Cantor digits whose prescribed gaps point in regular-simplex directions. A square-summable vertical rise makes the inequality hold at equality. Section~\ref{sec:sra} explicitly modifies the orthogonal staircase of \cite[Example 3.5]{ST}. These descriptions identify the proposed contributions of this draft. A full priority assessment remains part of the collaborative project.

\section{Finite length below the critical parameter}\label{sec:positive}
We prove a bound for every finite ordered sample. Uniformity in the number of sample points then gives the result for arbitrary curve fragments. It suffices initially to assume
\[
 0\le\lambda<\frac1{d-1}.
\]
A negative parameter satisfies the same condition with parameter zero. In fact, the negative case has a direct metric estimate. With a fixed terminal point $z=x_N$, equation~\eqref{eq:rough} telescopes to
$(-\lambda)\sum_i d_X(x_i,x_{i+1})\le d_X(x_0,z)$.
This observation also appears in \cite[Theorem 4.7]{DT}.

\subsection{The two estimates inherited from the metric condition}
Write $x_0,\ldots,x_N$ for a finite sample satisfying \eqref{eq:rough}. An equality $x_i=x_k$ for $i<k$ forces $x_j=x_i$ for every $i<j<k$, since
$d_X(x_j,x_i)\le\lambda d_X(x_i,x_j)$.
We may collapse repeated consecutive values.

For $i<j$, put $u_{ij}=(x_j-x_i)/|x_j-x_i|$.
\begin{lemma}[Angles and bounded turning]\label{lem:basic}
For $i<j<k$ one has
\begin{equation}\label{eq:angle}
 u_{ij}\cdot u_{ik}
 \ge-\lambda+\frac{(1-\lambda^2)|x_j-x_i|}{2|x_k-x_i|}.
\end{equation}
In any metric space, for $a\le b$,
\begin{equation}\label{eq:bt}
 \diam\{x_a,\ldots,x_b\}\le B\,d_X(x_a,x_b),
 \qquad B=\frac{2(1+\lambda)}{1-\lambda}.
\end{equation}
\end{lemma}
\begin{proof}
Set $A=|x_j-x_i|$, $D=|x_k-x_i|$ and $E=|x_k-x_j|$. The hypothesis is $E\le D+\lambda A$. Squaring and using
$E^2=A^2+D^2-2AD(u_{ij}\cdot u_{ik})$
gives \eqref{eq:angle}. This is the time-reversed estimate of \cite[Proposition 2.4]{DDD}.

For $a\le t\le b$, the hypothesis and the triangle inequality give
\[
 d_X(x_t,x_b)
 \le d_X(x_a,x_b)+\lambda d_X(x_a,x_t)
 \le(1+\lambda)d_X(x_a,x_b)+\lambda d_X(x_t,x_b).
\]
Thus every point in the subchain lies within $(1+\lambda)/(1-\lambda)$ times its endpoint distance from $x_b$. Apply the triangle inequality to two such points. This is \cite[Lemma 4.4]{DT}.
\end{proof}

Bounded turning says that a subchain with close endpoints must stay within a comparable diameter. It will prevent unlimited backtracking in a projection.

\subsection{A line that detects every forward chord}
\begin{lemma}[Avoiding an equatorial band]\label{lem:slab}
Let $A\subset S^{d-1}$ be finite, with $u\cdot v\ge-\lambda$ for every $u,v\in A$. If
\[
 0<\delta<1,\qquad (d-1)\lambda+d\delta^2<1,
\]
there is $p\in S^{d-1}$ such that $|p\cdot u|\ge\delta$ for every $u\in A$.
\end{lemma}

Here the hyperplane $p^\perp$ misses an entire band of the direction set. Directions on both sides of that hyperplane are allowed. The absolute value in the conclusion will allow discontinuous curves whose secants do not share a single open hemisphere.

We first recall the convexity calculation behind the lemma.
\begin{lemma}[Simplex obstruction]\label{lem:simplex}
If a finite set of unit vectors in an $m$-dimensional Euclidean space has pairwise scalar products strictly greater than $-1/m$, its convex hull misses zero.
\end{lemma}
\begin{proof}
If zero is in the convex hull, Carath\'eodory's theorem gives a representation
$0=\sum_{j=1}^q b_j v_j$ with $q\le m+1$, $b_j>0$ and $\sum_jb_j=1$. To recall the reduction, a representation with more than $m+1$ terms has an affine dependence $\sum_j t_jv_j=0$, $\sum_jt_j=0$. Move its weights along this dependence until one weight vanishes and repeat. For $q\ge2$ the scalar-product bound now gives
\[
 0=\left|\sum_j b_jv_j\right|^2
 >\left(1+\frac1m\right)\sum_jb_j^2-\frac1m
 \ge \frac{m+1}{mq}-\frac1m\ge0,
\]
a contradiction. The case $q=1$ is immediate. At the boundary the unit vertices of a centred regular $m$-simplex have scalar products $-1/m$ and average zero.
\end{proof}

This is the same Carath\'eodory and scalar-product calculation used in the hemispherical Lemma 3.1 of \cite{DDD}. We apply it in a tangent space of one lower dimension.

\begin{proof}[Proof of Lemma~\ref{lem:slab}]
Choose a $C^1$ function $f\colon[-1,1]\to\R$ with
\[
 f'(s)=(\delta^2-s^2)_+ .
\]
Maximize $F(p)=\sum_{u\in A}f(p\cdot u)$ on the unit sphere. A direction $u$ is active when $|p\cdot u|<\delta$. Its tangent projection is
$w_u=u-(p\cdot u)p\in p^\perp$.
The derivative along every tangent direction vanishes, so
\begin{equation}\label{eq:balance}
 \sum_{u\text{ active}} f'(p\cdot u)w_u=0.
\end{equation}
If any direction is active, its projection is nonzero. For two active directions,
\[
 w_u\cdot w_v\ge-\lambda-\delta^2,\qquad
 |w_u|,|w_v|\ge\sqrt{1-\delta^2},
\]
and therefore
\begin{equation}\label{eq:tangent}
 \frac{w_u\cdot w_v}{|w_u|\,|w_v|}
 \ge-\frac{\lambda+\delta^2}{1-\delta^2}>-\frac1{d-1}.
\end{equation}
If the numerator is nonnegative the displayed lower bound follows immediately. If it is negative, the lower bound on the denominator gives the stated estimate.

The positive coefficients in \eqref{eq:balance}, after incorporating $|w_u|$ and renormalizing their sum, put zero in the convex hull of the unit tangent projections. Their space has dimension $d-1$, so Lemma~\ref{lem:simplex} contradicts \eqref{eq:tangent}. There are no active directions, which proves the assertion.
\end{proof}

One can view \eqref{eq:balance} as an equilibrium of positive forces in a tangent plane. The angle restriction prevents such an equilibrium among directions inside the band. At a maximum the band must therefore be empty. This explains the change from $1/d$ to $1/(d-1)$.

\paragraph{Two low-dimensional cases.}
For $d=2$ the tangent space is a line. Its unit directions are $+1$ and $-1$. Both can occur only if a pair has scalar product $-1$. Any strict bound above $-1$ makes all active projections point in the same direction, so they cannot balance. For $d=3$, Carath\'eodory reduces a putative balance in the tangent plane to at most three directions. Three directions surrounding zero must include a pair at angle at least $120^\circ$. This is the geometric meaning of the bound $-1/2$. Figure~\ref{fig:balance} shows these obstructions.

\begin{figure}[htbp]
\centering\includegraphics[width=.94\linewidth]{figures/tangent_balance.pdf}
\caption{The tangent-projection argument in the first two dimensions where it is useful. In the left panel $p$ is horizontal and the shaded strip is the active band. The tangent projections point upwards. In the right panel a regular triangle gives the limiting balance in the tangent plane of $S^2$.}\label{fig:balance}
\end{figure}

\subsection{Turning projected gaps into a length bound}
Put
\begin{equation}\label{eq:delta}
 \delta=\sqrt{\frac{1-(d-1)\lambda}{2d}},\qquad h=\delta/2.
\end{equation}
Choose a finite $h$-net $P\subset S^{d-1}$ in Euclidean distance. Apply Lemma~\ref{lem:slab} to all the forward directions $u_{ij}$ from a fixed $x_i$, using \eqref{eq:angle}. Approximate the resulting normal by a member $p_i\in P$. For every $j>i$,
\begin{equation}\label{eq:proj}
 |p_i\cdot(x_j-x_i)|\ge h|x_j-x_i|.
\end{equation}
We assign the outgoing step from $x_i$ to this normal.

Fix $p\in P$. List the indices $i<N$ assigned to $p$, in time order, and append $N$. The projection $z_i=p\cdot x_i$ is injective on distinct points of this list. Each earlier listed point satisfies \eqref{eq:proj} with every later listed point. Let
$\ell_i=|x_{i+1}-x_i|$
denote an outgoing step of the \emph{original} sample. Its next listed index need not be $i+1$.

For $s>0$, cut the ordered list just after each index with $\ell_i>Bs/h$. If listed points $x_a,x_b$ lie on opposite sides of such a cut, then $a\le i<i+1\le b$, and
\[
 \ell_i\le\diam\{x_a,\ldots,x_b\}
 \le B|x_b-x_a|\le (B/h)|z_b-z_a|.
\]
Thus all projections on opposite sides of that cut are more than $s$ apart.

Join listed projections by an edge whenever their distance is at most $s$. If there are $k$ time cuts, this graph has at least $k+1$ components. Spatially sort the projections as $z_{(1)}<\cdots<z_{(q)}$. The number of components is exactly
\[
 1+\#\{j\mid z_{(j+1)}-z_{(j)}>s\}.
\]
The reason is that points connected through consecutive gaps at most $s$ form one component, and a gap greater than $s$ cannot be crossed by an edge. Consequently
\begin{equation}\label{eq:counts}
 \#\{i\mid p_i=p,\ \ell_i>Bs/h\}
 \le \#\{j\mid z_{(j+1)}-z_{(j)}>s\}.
\end{equation}
The layer-cake identity $a=\int_0^\infty\mathbf1_{s<a}\,ds$, applied to both finite sums, gives
\begin{equation}\label{eq:color}
 \frac hB\sum_{i:\ p_i=p}\ell_i
 \le\sum_{j=1}^{q-1}(z_{(j+1)}-z_{(j)})
 =z_{(q)}-z_{(1)}
 \le\diam\{x_0,\ldots,x_N\}.
\end{equation}
Appending $N$ ensures that a cut after the last assigned origin still has a point on its right. Figure~\ref{fig:gaps} illustrates a time cut and the spatial gap it forces.

\begin{figure}[htbp]
\centering\includegraphics[width=.92\linewidth]{figures/projection_gaps.pdf}
\caption{A schematic projection of an ordered sample. Green points precede a time cut and red points follow it. A sufficiently long outgoing step forces every green-red distance to exceed the comparison scale. Sorting on the line exposes an empty gap. The proof counts components at each scale so that multiple time cuts are controlled simultaneously.}\label{fig:gaps}
\end{figure}

Summing \eqref{eq:color} over $p\in P$ proves
\begin{equation}\label{eq:constant}
 \sum_{i=0}^{N-1}\ell_i
 \le \frac{2B|P|}{\delta}\diam\{x_0,\ldots,x_N\}.
\end{equation}
This is uniform over finite samples and proves Theorem~\ref{thm:euclid}(1). In dimension one, use the identity projection, $P=\{1\}$ and $h=1$. Equations~\eqref{eq:counts}--\eqref{eq:color} apply directly for every $\lambda<1$.

\begin{remark}[The spanning-tree interpretation]\label{rem:mst}
For a finite metric space, let $k(s)$ be the number of components of its graph of edges of length at most $s$. Kruskal's construction \cite{Kruskal} shows that its minimum spanning-tree weight is
$\int_0^\infty(k(s)-1)\,ds$.
Indeed, as $s$ passes the successive tree-edge weights, the number of components drops by the corresponding multiplicity. On a line the minimum spanning tree consists of the spatially consecutive gaps. The right-hand side of \eqref{eq:counts}, integrated in $s$, is exactly this tree weight. Bounded turning permits each long chronological step to force a component separation. The argument also explains why we can bound the original outgoing steps without first bounding each coloured subsequence's variation.
\end{remark}

\section{A bounded graph of infinite length at equality}\label{sec:construction}
Let $d\ge3$ and put $c=1/(d-1)$. Split $\R^d=H\oplus\R e$, where $e$ is a unit vector and $H$ has dimension $d-1$. Choose unit vectors $h_1,\ldots,h_d\in H$ with
\begin{equation}\label{eq:regsimplex}
 \sum_{j=1}^d h_j=0,\qquad
 h_i\cdot h_j=-c\quad(i\ne j).
\end{equation}
They are the vertices of a regular simplex. Extend the sequence periodically.

\subsection{Why three horizontal directions work}
For $d=3$ take
\[
 h_1=(1,0),\quad
 h_2=(-1/2,\sqrt3/2),\quad
 h_3=(-1/2,-\sqrt3/2)
\]
in the horizontal plane. These are the same boundary directions as in Figure~\ref{fig:balance}. Pure horizontal chords in these three directions have pairwise scalar products at least $-1/2$. A common positive vertical component improves that bound. The construction makes an entire curve whose chords remain sufficiently close to the union of the three vertical half-planes generated by $e$ and $h_j$.

The length mechanism resembles the Cantor staircase. There are $2^{n-1}$ middle-third gaps of level $n$. Giving each such gap horizontal displacement $2^{-n}a_n h_n$ contributes total horizontal length $a_n/2$ at that level. We choose $\sum_n a_n=\infty$ so that the curve has infinite length. We give it vertical displacement $2^{-n}a_n^2 e$. This costs total rise $a_n^2/2$, and $\sum_n a_n^2$ will converge. The different summability of $a_n$ and $a_n^2$ is the same elementary distinction that lets square-summable coordinate increments have divergent total length in Hilbert space.

A small technical issue is that defining gap displacements also constrains the endpoints of every Cantor interval. The vectors $W_n,V_n$ below solve these endpoint constraints by telescoping.

\subsection{Prescribing every gap}
For $n\ge1$ put
\begin{equation}\label{eq:weights}
 a_n=\frac1{\lceil n/d\rceil},\qquad m_n=d\lceil n/d\rceil,
 \qquad L=24d(d-1),\qquad \kappa=\frac{3d}{L}=\frac c8 .
\end{equation}
The weight is constant during each period of $d$ vectors. Define
\begin{equation}\label{eq:WV}
 W_n=\sum_{k=n}^{m_n}a_kh_k+
       \left(L+\sum_{k=n}^\infty a_k^2\right)e,
 \qquad V_n=W_n-\frac12W_{n+1}.
\end{equation}
The horizontal part of $W_n$ is the remainder of the current period. Since a full period sums to zero, the formulas give
\begin{equation}\label{eq:tail}
 W_n-W_{n+1}=a_nh_n+a_n^2e,\qquad
 \sum_{k=n}^\infty2^{-k}V_k=2^{-n}W_n.
\end{equation}
For the second identity, sum the definition of $V_k$ up to $k=M$ and observe that the final term is $2^{-M-1}W_{M+1}$, which tends to zero.

If $v_H,v_z$ denote horizontal and vertical components, then
\begin{equation}\label{eq:digitbounds}
 |(V_k)_H|\le\frac32 d a_k,\qquad (V_k)_z\ge L/2.
\end{equation}
Indeed, $|(W_k)_H|\le d a_k$ and $a_{k+1}\le a_k$. For the vertical bound, let $T_k=\sum_{j\ge k}a_j^2$. Then
$(V_k)_z=L/2+a_k^2+T_{k+1}/2$.

Let $C\subset[0,1]$ be the middle-thirds Cantor set. Its address map uses
$t=\sum_{k\ge1}2b_k3^{-k}$ with $b_k\in\{0,1\}$.
Define
\begin{equation}\label{eq:cantormap}
 \gamma(t)=\sum_{k\ge1}2^{-k}b_kV_k\qquad(t\in C)
\end{equation}
and extend linearly over each complementary interval. Boundedness of $V_k$ gives uniform convergence. More explicitly, the image of a fixed-prefix interval of depth $n$ lies in a set of diameter $O(2^{-n})$. The image of each filled gap lies in the segment between its endpoint images. These two observations prove continuity of the completed map on $[0,1]$.

The endpoints of a level-$n$ gap have identical earlier digits and then tails $0,1,1,\ldots$ and $1,0,0,\ldots$. By \eqref{eq:tail}, their displacement is
\begin{equation}\label{eq:gap}
 G_n=2^{-n}V_n-\sum_{k>n}2^{-k}V_k
     =2^{-n}(a_nh_n+a_n^2e).
\end{equation}
At level $n$ the sum of the lengths of these disjoint segments is at least $a_n/2$. Put the endpoints of the gaps from any finite collection of levels into a partition. Its length is at least half the corresponding partial sum of $\sum_n a_n$. Hence $\ell(\gamma)=\infty$.

For dimension three, the horizontal parts of $W_n$ during a block with weight $a$ are $0,-a h_1,a h_3$. For the first two digits of that block, the horizontal parts of $V_n$ are $a h_1/2$ and $-a h_1-a h_3/2$. For its last digit the horizontal part is $a h_3$. These formulas may help check how the three gap directions arise from the digit series. Figure~\ref{fig:actual} plots the first few levels.

\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{figures/curve_projections.pdf}
\caption{Finite drawings of the dimension-three construction, with the exact weights of \eqref{eq:weights}. Green, red and blue identify the three simplex directions of the gaps. Grey segments join the endpoints of the remaining Cantor pieces. In the third panel height has been divided by the total height, so displayed angles are rescaled. The proof uses Euclidean angles before this rescaling.}\label{fig:actual}
\end{figure}

\subsection{The chord decomposition}
It remains to prove the inequality for every ordered triple, including points inside the filled gaps.
\begin{lemma}\label{lem:chords}
Every forward chord $u=\gamma(t)-\gamma(s)$, $s<t$, has a representation
\begin{equation}\label{eq:decomp}
 u=xh_n+ze+E,\qquad
 x\ge0,\quad z\ge a_nx,\quad E\in H,\quad |E|\le\kappa a_nz
\end{equation}
for some level $n$.
\end{lemma}
\begin{proof}
Starting at the first Cantor interval, descend into a common child for as long as both parameters lie in that child. This process eventually stops, since distinct parameters cannot lie in nested intervals whose lengths tend to zero. At the first separating interval of level $n$, $[s,t]$ is formed from a possible terminal part of the left child, a fraction of its middle gap, and a possible initial part of the right child. If both points lie in the same middle gap, only the gap fraction is needed. An endpoint inside that gap gives a partial crossing. Figure~\ref{fig:split} shows the case crossing the entire gap.

The chord from a point in a child to its right endpoint is a nonnegative combination of $2^{-k}V_k$ for $k>n$. For a Cantor point the coefficients are its missing digits, since the right endpoint has all subsequent digits one. The chord from a child's left endpoint to a point in that child has the same property using its present digits. If a point is in a descendant filled gap, its coefficients are convex combinations of the coefficients at that gap's endpoints. All coefficients remain nonnegative.

For $k>n$, \eqref{eq:digitbounds} gives
$|(V_k)_H|\le\kappa a_n(V_k)_z$.
The horizontal norm of the sum of the two child contributions is consequently at most $\kappa a_n$ times their vertical rise. A fraction $\theta\in[0,1]$ of the gap contributes
$x h_n+a_nx e$ with $x=\theta2^{-n}a_n$. Adding the child contributions gives \eqref{eq:decomp}.
\end{proof}

\begin{figure}[htbp]
\centering\includegraphics[width=.94\linewidth]{figures/chord_split.pdf}
\caption{The first interval at which two parameters separate. The remainder terms from the children have small horizontal displacement compared with their rise. A partial crossing changes only the coefficient of $G_n$.}\label{fig:split}
\end{figure}

The vertical coordinate is nondecreasing by the decomposition. Every interval $s<t$ contains a positive-length portion of some complementary gap, since the Cantor set has empty interior. Equation~\eqref{eq:gap} makes the rise on that portion positive. Splitting at its endpoints shows the total rise is strictly positive. Thus $\gamma$ is injective and is a continuous graph over its vertical coordinate.

\subsection{Paying for the horizontal error at the endpoint}
For a chord in \eqref{eq:decomp}, let
\[
 w=xh_n+ze,\qquad P=|w|,\qquad r=z/P.
\]
The unit vector $w/P$ is the ideal direction obtained by removing $E$. Since $a_n\le1$ and $z\ge a_nx$,
\[
 r\ge\frac{a_n}{\sqrt{1+a_n^2}}\ge\frac{a_n}{\sqrt2}.
\]
For any nonzero vectors $u,w$ the normalization inequality
\[
 \left|\frac{u}{|u|}-\frac{w}{|w|}\right|
 \le\frac{2|u-w|}{|w|}
\]
follows by adding and subtracting $u/|w|$ and using
$\big||u|-|w|\big|\le|u-w|$. In our case it gives
\begin{equation}\label{eq:uniterror}
 \left|\frac{u}{|u|}-\frac wP\right|
 \le2\sqrt2\,\kappa r^2.
\end{equation}

For another forward chord use $v,w',P',r'$. From the regular-simplex bound and nonnegative vertical coordinates,
\begin{align}
 \frac wP\cdot\frac{w'}{P'}
 &\ge -c\sqrt{1-r^2}\sqrt{1-(r')^2}+rr'\notag\\
 &\ge -c+\frac c2\big(r^2+(r')^2\big).\label{eq:margin}
\end{align}
The second line uses
$\sqrt{(1-r^2)(1-(r')^2)}\le1-(r^2+(r')^2)/2$,
which is the arithmetic-geometric mean inequality.

The gain in \eqref{eq:margin} is quadratic in vertical proportions. Equation~\eqref{eq:uniterror} makes the normalization error quadratic in those same proportions. Passing to the actual directions costs at most
$2\sqrt2\kappa(r^2+(r')^2)$.
With $\kappa=c/8$ this leaves the positive margin
\begin{equation}\label{eq:allchords}
 \frac{u\cdot v}{|u|\,|v|}
 \ge -c+
 \left(\frac c2-2\sqrt2\kappa\right)\big(r^2+(r')^2\big)
 \ge -c.
\end{equation}
The choice of $a_n^2$ in the vertical gaps is what matches the two quadratic terms. A fixed error bound without this dependence would leave a loss at the critical parameter.

For successive chords $u=y-x$ and $v=z-y$, projection onto $v/|v|$ gives
\[
 |z-x|=|u+v|\ge\frac{(u+v)\cdot v}{|v|}
 \ge |v|-c|u|.
\]
This is \eqref{eq:rough}. Projecting onto $u/|u|$ gives the reverse-time inequality. The proof of Theorem~\ref{thm:euclid} is complete.

\section{Finite polygonal examples and the length constant}\label{sec:finite}
For a useful finite version, take a positive multiple $N$ of $d$ and replace the weights in the preceding construction by
\[
 a_k=N^{-1/2}\quad(k\le N),\qquad a_k=0\quad(k>N).
\]
Keep the same $L$ and formulas for $W_n,V_n$. Complete each terminal depth-$N$ Cantor interval by its vertical endpoint segment. This gives a finite polygonal arc. Its full displacement is
$W_1/2=(L+1)e/2$.
Rescale to height one and call the resulting arc $P_N$.

A chord lying in a terminal segment is vertical. Every other chord is handled by the preceding decomposition at some $n\le N$, and satisfies $r^2\ge1/(N+1)$. Since
$c/2-2\sqrt2\kappa=c(1/2-\sqrt2/4)>c/8$,
equation~\eqref{eq:allchords} shows that any two forward unit chords have scalar product at least
\begin{equation}\label{eq:finite}
 -c+\frac{c}{4(N+1)}.
\end{equation}
The preceding projection argument converts this to both metric inequalities.

Summing the horizontal gap lengths gives
\begin{equation}\label{eq:finite-length}
 \ell(P_N)\ge\frac{\sqrt N}{L+1}.
\end{equation}
Every chord from the starting point, or to the terminal point, is a nonnegative combination of digit vectors, allowing interpolated coefficients. Since all $a_k\le1$, its horizontal norm is at most $\kappa$ times its vertical rise. This also holds for a point on a completed terminal segment, by interpolation. Thus
\begin{equation}\label{eq:endslope}
 |\operatorname{proj}_H(P_N(t)-P_N(0))|
 \le\kappa (P_N(t)-P_N(0))_z
\end{equation}
and the analogous terminal inequality holds. In particular $\diam P_N$ is bounded independently of $N$.

Let $K_d(\lambda)$ be the supremum of length divided by image diameter over nonconstant rough $\lambda$-self-monotone curves. For $d\ge3$, the finite examples and the positive proof give
\begin{equation}\label{eq:rates}
 (c_d-\lambda)^{-1/2}\ \lesssim_d\ K_d(\lambda)
 \ \lesssim_d\ (c_d-\lambda)^{-d/2}
 \qquad(\lambda\uparrow c_d).
\end{equation}
For the lower bound, choose $N$ divisible by $d$ just below
$c_d/(4(c_d-\lambda))-1$ and use \eqref{eq:finite}. For the upper bound, a sphere net of mesh $\delta/2$ can have size $O_d(\delta^{1-d})$. To see this, take a maximal separated set. The disjoint Euclidean balls of radius $\delta/4$ about its points lie in the annulus with radii $1\pm\delta/4$. Comparing volumes gives that order. Equation~\eqref{eq:constant} and $\delta\asymp_d\sqrt{c_d-\lambda}$ prove the bound. Here $B$ stays bounded as $\lambda\uparrow c_d<1$. Determining the sharp growth in \eqref{eq:rates} remains open in this draft.

\section{Transferring the result to smooth manifolds}\label{sec:manifold}
Daniilidis, Deville, Durand-Cartagena and Rifford prove finite length for self-contracted curves contained in compact subsets of a smooth Riemannian manifold \cite{DDDR}. Their discussion of the exponential map and the Riemannian cosine law develops the local geometric estimates underlying their argument. The local estimate below uses the same standard geodesic equation and first-variation tools. It is stated for distance differences because the additional roughness term is proportional to one specified chord.

\subsection{A local estimate for distance differences}
\begin{lemma}\label{lem:riem-compare}
Use smooth coordinates near $o\in M$ with $g(o)=I$. There are $r_0>0$ and $A<\infty$ such that for coordinate points $x,y,z$ in the Euclidean ball $B(o,r)$, $r<r_0$,
\begin{equation}\label{eq:distance-error}
 \left|\big(d_g(y,z)-d_g(x,z)\big)
       -\big(|y-z|-|x-z|\big)\right|
 \le Ar|y-x|.
\end{equation}
The constants can be chosen uniformly for centres in a compact part of a fixed smooth chart where the metric equals $I$.
\end{lemma}
\begin{proof}
Take a larger strongly convex neighbourhood contained in the chart. Shrink $r_0$ so that the points and their minimizing geodesics remain there. Local metric comparability bounds the length of a geodesic between points in $B(o,r)$ by $O(r)$ and keeps it within coordinate distance $O(r)$ of $o$. There $g=I+O(r)$.

Fix $x\ne z$ and let $\eta\colon[0,\ell]\to M$ be their unit-speed minimizing geodesic. Metric comparison with the coordinate segment gives
\[
 \ell=(1+O(r))|z-x|.
\]
The geodesic equation, bounded Christoffel symbols and bounded coordinate velocity give $|\eta''|=O(1)$. Integrating this estimate gives
\[
 \eta'(0)=\frac{z-x}{\ell}+O(\ell)
          =\frac{z-x}{|z-x|}+O(r).
\]
First variation says that the coordinate differential of $d_g(\,\cdot\,,z)$ at $x$ is the covector $-g(x)\eta'(0)$. It therefore differs from the differential of $|\,\cdot\,-z|$ by $O(r)$, uniformly even as $x$ approaches $z$. Integrate the differential of their difference along the straight coordinate segment from $x$ to $y$. If it meets $z$, split the segment there and use continuity. This proves \eqref{eq:distance-error}. All constants used above are uniform under the asserted compactness conditions.
\end{proof}

Taking $z=x$ in \eqref{eq:distance-error} gives $(1-Ar)|y-x|\le d_g(x,y)\le(1+Ar)|y-x|$. More generally, a rough inequality with parameter $\lambda\in[0,1]$ for either metric implies the one for the other with parameter at most $\lambda+A'r$, for a uniform $A'$. For example, transferring from Euclidean distance to $d_g$ gives
\[
 d_g(y,z)-d_g(x,z)
 \le(\lambda+Ar)|y-x|
 \le\frac{\lambda+Ar}{1-Ar}\,d_g(x,y).
\]
This works for arbitrarily unbalanced triples. A multiplicative comparison of the three separate side lengths would introduce an error proportional to $|x-z|$, which can be much larger than $|x-y|$.

\subsection{Finite length on a complete manifold}
Let $0\le\lambda<c_d$. Hopf--Rinow makes the closure of any bounded image compact. Cover it by finitely many coordinate balls on which Lemma~\ref{lem:riem-compare} transfers the inequality to Euclidean distance with parameter strictly less than $c_d$. Choose each ball with its own orthonormal coordinates at the centre.

For a finite ordered sample, assign each point to one covering ball. In each ball the chronological subsequence satisfies the transferred Euclidean inequality. Theorem~\ref{thm:euclid}(1) and local metric comparison bound its total Riemannian length by a constant depending on that ball and $\lambda$, uniformly over samples.

For each outgoing step $x_i\to x_{i+1}$, let $x_j$ be the next point assigned to the same ball, when it exists. Equation~\eqref{eq:bt}, valid in every metric space, gives
\[
 d_g(x_i,x_{i+1})\le B d_g(x_i,x_j).
\]
Sum these estimates using the subsequence length bounds. The last outgoing step assigned to each ball contributes at most the full image diameter. The finite number of balls gives a uniform bound for the whole sample and proves finite length. Negative $\lambda$ follows from the parameter-zero case.

\subsection{The endpoint inside a coordinate neighbourhood}
Assume $d\ge3$. Choose a short unit-speed geodesic and Fermi coordinates $(y,z)\in\R^{d-1}\times\R$ around it. These coordinates use a parallel orthonormal normal frame along the geodesic and the normal exponential map. The geodesic is the axis $y=0$, and $g=I$ on that axis. Work in a relatively compact such chart.

Place vertically consecutive, translated copies of $P_{dm}$ from Section~\ref{sec:finite} in this chart. Give the $m$-th block height
\[
 s_m=\eta m^{-3/2},\qquad m=1,2,\ldots,
\]
where $\eta>0$ will be chosen small. Each block starts and ends on the axis. Include the limiting endpoint at height $\sum_ms_m$. The blocks form a continuous injective graph. Their uniform diameter bound makes continuity at the limiting endpoint immediate. By \eqref{eq:finite-length},
\[
 \sum_m\ell_{\mathrm{Eucl}}(s_m P_{dm})
 \ge\frac{\eta\sqrt d}{L+1}\sum_m\frac1m=\infty.
\]
Local metric comparability preserves infinite length.

For triples in a single block, \eqref{eq:finite} gives the Euclidean parameter at most
$c-c/[4(dm+1)]$.
Each block lies in a coordinate ball of radius $O(s_m)$ about its starting point, where $g=I$. Lemma~\ref{lem:riem-compare} transfers its inequality at a cost $O(s_m)$ with a constant uniform in $m$. Since
$\sup_m (dm+1)m^{-3/2}<\infty$,
one sufficiently small choice of $\eta$ absorbs this cost in the angular margin for every block.

Consider a triple spanning more than one block. At least one of its successive chords crosses a boundary or has a boundary point as an endpoint. By \eqref{eq:endslope}, this chord has horizontal norm at most $\kappa$ times its vertical rise. To see this, decompose it into an end piece, full vertical block displacements and a beginning piece. The same bound holds for chords to the limiting endpoint by passage to the limit. The other chord has nonnegative vertical component. Their normalized Euclidean scalar product is therefore at least $-\kappa$. Indeed, the horizontal norm of the first unit chord is at most $\kappa$, and the vertical contribution to the scalar product is nonnegative.

Projecting as in Section~\ref{sec:construction} gives both Euclidean metric inequalities with parameter $\kappa$. The whole curve lies in a ball of radius $O(\eta)$. Lemma~\ref{lem:riem-compare} on this ball transfers both inequalities at a cost $O(\eta)$. Choose $\eta$ small enough that $\kappa+O(\eta)<c$. All triples now satisfy the endpoint inequality. Scaling $\eta$ further places the example in the prescribed neighbourhood.

In dimension two the finite-length argument applies for every $\lambda<1$. The upper limit $1$ is part of the parameter convention. This completes the proof of Theorem~\ref{thm:riemann}.

\section{An infinite-length arc with no infinite SRA subset}\label{sec:sra}
Durand-Cartagena and Tyson's Question 5.8 asks whether the existence of a bounded unrectifiable self-monotone curve forces an infinite small-rough-angle subset \cite{DT}. Recall their definition. For $0\le\alpha<1$, a metric space satisfies $\mathrm{SRA}(\alpha)$ if
\begin{equation}\label{eq:sra}
 d_X(x,y)\le
 \max\{d_X(x,z),d_X(y,z)\}
 +\alpha\min\{d_X(x,z),d_X(y,z)\}
 \quad(x,y,z\in X).
\end{equation}
Being SRA-full means having an infinite subset satisfying this condition for some fixed $\alpha$. Being SRA-free means having a uniform finite bound on the size of such subsets at a specified parameter. The absence of an infinite subset alone does not assert such a uniform bound. This distinction is relevant to the following example.

\begin{proposition}\label{prop:sra}
There is a compact metric arc $X$, with the chord metric inherited from $\ell^2$, having a self-contracted parametrization of infinite length and no infinite $\mathrm{SRA}(\alpha)$ subset for any $\alpha<1$.
\end{proposition}

Stepanov and Teplitskaya's Example 3.5 \cite{ST} is the orthogonal staircase with increments $e_k/k$. It is bounded since $\sum k^{-2}<\infty$, self-contracted by coordinatewise monotonicity, and of infinite length since $\sum k^{-1}=\infty$. Their example also notes the continuous polygonal version. We add one extra coordinate tending to its limit sufficiently slowly. This makes widely separated points near the terminal endpoint look almost collinear, which excludes an infinite SRA subset.

\begin{proof}
Let $e_0,e_1,\ldots$ be an orthonormal basis of $\ell^2$ and put
\[
 v_n=(1-n^{-1/4})e_0+\sum_{k=1}^{n-1}\frac{e_k}{k},
 \qquad
 v_\infty=e_0+\sum_{k=1}^\infty\frac{e_k}{k}.
\]
Join $v_n$ to $v_{n+1}$ by a segment, in order, and include $v_\infty$. Let $X$ be this image with its ambient metric. The strictly increasing zeroth coordinate parametrizes it as a graph over $[0,1]$. Continuity at the last endpoint follows from $v_n\to v_\infty$ and the same convergence on each segment. The graph is a continuous injective image of a compact interval, so it is a compact metric arc.

Every coordinate is nondecreasing. For $x<y<z$ in the arc order, each coordinate of $z-y$ lies between zero and the corresponding coordinate of $z-x$. Summing the squares gives $|z-y|\le|z-x|$, which is self-contraction. The $n$-th segment has length at least $1/n$, so the arc has infinite length.

Three distinct collinear points violate \eqref{eq:sra} for $\alpha<1$. Thus a putative infinite SRA subset has at most two points on each segment. It must have points on segments with indices tending to infinity. Ignore the terminal endpoint if it belongs to the subset.

For $x$ on the segment $[v_n,v_{n+1}]$, write
\[
 r(x)=1-x_0,\qquad
 w(x)=\operatorname{proj}_{e_0^\perp}(v_\infty-x).
\]
Uniformly on that segment,
\[
 r(x)\ge(n+1)^{-1/4},\qquad
 |w(x)|\le\left(\sum_{k\ge n}k^{-2}\right)^{1/2}=O(n^{-1/2}).
\]
In particular $|w(x)|/r(x)\to0$ at the terminal endpoint. Select points $x_j$ of the infinite subset with
$0<r(x_{j+1})\le r(x_j)/2$.
The forward chord $u_j=x_{j+1}-x_j$ has zeroth coordinate at least $r(x_j)/2$. Its transverse norm is at most
$|w(x_j)|+|w(x_{j+1})|=o(r(x_j))$.
Here both ratios $|w(x_i)|/r(x_i)$ tend to zero and $r(x_{j+1})\le r(x_j)/2$. Therefore $u_j/|u_j|\to e_0$.

For a given $\alpha<1$, two successive chords $u,v$ eventually have
$u\cdot v>\alpha |u|\,|v|$.
Project their sum onto whichever chord is longer. It follows that
\[
 |u+v|>\max(|u|,|v|)+\alpha\min(|u|,|v|),
\]
contradicting \eqref{eq:sra} for these three points.
\end{proof}

The original staircase supplies boundedness, infinite length and self-contraction. The added coordinate supplies the final asymptotic alignment. Thus the proof identifies precisely how this example changes the earlier construction.

\section{Supporting files and further work}
The source package contains this PDF, its complete LaTeX file and the vector figures used in it. It compiles with pdfLaTeX on a standard TeX installation. The figures are already included, so compilation needs no Python step. The program \texttt{make\_figures.py} regenerates the diagrams using Python, NumPy and Matplotlib. It computes the finite pictures directly from \eqref{eq:WV}--\eqref{eq:cantormap}. Its grey terminal segments are finite drawings of pieces whose infinite continuations remain in the construction. The README gives the commands and identifies each figure.

The mathematical proofs use exact inequalities and convergent series. The figure program is an illustration of those formulas. The package includes the proposed manuscript and its own figures and programs, with source links in the bibliography for the cited literature.

Three further tasks would develop the results. The two exponents in \eqref{eq:rates} leave room to understand the optimal length bound near the transition. The tangent-projection proof suggests asking how the threshold depends on a non-Euclidean finite-dimensional norm. The separate example in Proposition~\ref{prop:sra} invites quantitative bounds on the size of its finite SRA subsets. For the present proposed proof, useful points to check closely are the band-maximization Lemma~\ref{lem:slab}, the time-cut inequality~\eqref{eq:counts}, the chord representation~\eqref{eq:decomp} for interpolated endpoints, and the uniform distance-difference estimate~\eqref{eq:distance-error}. The novelty of these steps and the resulting statements also needs assessment against the cited literature and subsequent work.


\begin{thebibliography}{99}
\bibitem{DT}
E. Durand-Cartagena and J. T. Tyson,
\emph{Metric spaces with small rough angles and the rectifiability of rough self-contracted curves},
J. Lond. Math. Soc. \textbf{114} (2026), e70691.
\href{https://doi.org/10.1112/jlms.70691}{doi:10.1112/jlms.70691}.
The preprint uses \emph{self-contracting} in its title.
\href{https://arxiv.org/abs/2504.03362}{arXiv:2504.03362v2}.
The question and theorem numbers cited here follow that preprint.

\bibitem{DDD}
A. Daniilidis, R. Deville and E. Durand-Cartagena,
\emph{Metric and geometric relaxations of self-contracted curves},
J. Optim. Theory Appl. \textbf{182} (2019), 81--109.
\href{https://doi.org/10.1007/s10957-018-1408-0}{doi:10.1007/s10957-018-1408-0}.
\href{https://arxiv.org/abs/1802.09637}{arXiv:1802.09637}.

\bibitem{MP}
P. Manselli and C. Pucci,
\emph{Maximum length of steepest descent curves for quasi-convex functions},
Geom. Dedicata \textbf{38} (1991), 211--227.
\href{https://doi.org/10.1007/BF00181220}{doi:10.1007/BF00181220}.

\bibitem{DLS}
A. Daniilidis, O. Ley and S. Sabourau,
\emph{Asymptotic behaviour of self-contracted planar curves and gradient orbits of convex functions},
J. Math. Pures Appl. \textbf{94} (2010), 183--199.
\href{https://arxiv.org/abs/0809.0150}{arXiv:0809.0150}.

\bibitem{DDDL}
A. Daniilidis, G. David, E. Durand-Cartagena and A. Lemenant,
\emph{Rectifiability of self-contracted curves in the Euclidean space and applications},
J. Geom. Anal. \textbf{25} (2015), 1211--1239.
\href{https://arxiv.org/abs/1211.3227}{arXiv:1211.3227}.

\bibitem{LMV}
M. Longinetti, P. Manselli and A. Venturi,
\emph{On steepest descent curves for quasi convex families in $\R^n$},
Math. Nachr. \textbf{288} (2015), 420--442.
\href{https://doi.org/10.1002/mana.201300133}{doi:10.1002/mana.201300133}.

\bibitem{ST}
E. Stepanov and Y. Teplitskaya,
\emph{Self-contracted curves have finite length},
J. Lond. Math. Soc. \textbf{96} (2017), 455--481.
\href{https://doi.org/10.1112/jlms.12068}{doi:10.1112/jlms.12068}.
\href{https://arxiv.org/abs/1707.04922}{arXiv:1707.04922}.

\bibitem{Z}
V. Zolotov,
\emph{Sets with small angles in self-contracted curves},
preprint (2018).
\href{https://arxiv.org/abs/1804.00234}{arXiv:1804.00234v2}.

\bibitem{EF}
P. Erd\H{o}s and Z. F\"uredi,
\emph{The greatest angle among $n$ points in the $d$-dimensional Euclidean space},
in \emph{Combinatorial Mathematics} (Marseille-Luminy, 1981),
North-Holland Math. Stud. \textbf{75}, North-Holland, Amsterdam (1983), 275--283.
\href{https://combinatorica.hu/~p_erdos/1983-30.pdf}{Author archive}.

\bibitem{Rankin}
R. A. Rankin,
\emph{The closest packing of spherical caps in $n$ dimensions},
Proc. Glasgow Math. Assoc. \textbf{2} (1955), 139--144.
\href{https://doi.org/10.1017/S2040618500033219}{doi:10.1017/S2040618500033219}.

\bibitem{Kruskal}
J. B. Kruskal, Jr.,
\emph{On the shortest spanning subtree of a graph and the traveling salesman problem},
Proc. Amer. Math. Soc. \textbf{7} (1956), 48--50.
\href{https://doi.org/10.1090/S0002-9939-1956-0078686-7}{doi:10.1090/S0002-9939-1956-0078686-7}.

\bibitem{DDDR}
A. Daniilidis, R. Deville, E. Durand-Cartagena and L. Rifford,
\emph{Self-contracted curves in Riemannian manifolds},
J. Math. Anal. Appl. \textbf{457} (2018), 1333--1352.
\href{https://math.univ-cotedazur.fr/~rifford/Papiers_en_ligne/DDDR_2015.pdf}{Author manuscript}.

\end{thebibliography}
\end{document}